%% file: main.tex
\documentclass[11pt,a4paper]{article}
\input{layout}
\input{notation}
\begin{document}
\preprinttitle
\input{sections/experiment}
\startsheet
\input{sections/model}
\startsheet
\input{sections/prediction}
\startsheet
\input{sections/center}
\startsheet
\input{sections/limit}
\startsheet
\input{sections/angle}
\startsheet
\input{sections/choices}
\clearpage

\input{references}
\clearpage
\appendix
\pdfbookmark[1]{Appendices}{appendices}
\appendixguide
\input{sections/tables}
\input{sections/kernel}
\input{sections/separation}
\input{sections/quadratic}
\input{sections/finite}

\input{sections/checks}
\input{sections/other}
\end{document}

%% file: layout.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.88]{helvet}
\usepackage[final,protrusion=true,expansion=true]{microtype}
\usepackage[a4paper,textwidth=153mm,top=27mm,bottom=26mm,
            headheight=16pt,headsep=14pt,footskip=30pt]{geometry}
\usepackage{graphicx,booktabs,xcolor,caption,fancyhdr,needspace,titlesec}
\usepackage[round,authoryear]{natbib}
\usepackage{amsthm}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage[capitalize,noabbrev]{cleveref}
\newtheoremstyle{notes}{8pt}{5pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{notes}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\newenvironment{placedfigure}{\par\addvspace{11pt}\noindent\begin{minipage}{\linewidth}\captionsetup{type=figure}\centering}{\end{minipage}\par\addvspace{11pt}}
\newenvironment{placedtable}{\par\addvspace{10pt}\noindent\begin{minipage}{\linewidth}\captionsetup{type=table}\centering\small}{\end{minipage}\par\addvspace{10pt}}
\newcommand{\shorthead}[1]{\markboth{#1}{}}
\newcommand{\startsheet}{\clearpage}
\definecolor{accent}{HTML}{18516A}
\definecolor{ink}{HTML}{152F42}
\definecolor{slate}{HTML}{475F6E}
\definecolor{hairline}{HTML}{A8BCC6}
\hypersetup{
  pdftitle={Same Pairwise Counts, Opposite Rankings},
  pdfauthor={},pdfsubject={Course project on Transformer training dynamics},pdflang={en},
  colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
  pdfstartview=FitH,pdfdisplaydoctitle=true}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1.5pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 1pt minus 1pt}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\color{slate}\thepage}%
  }

\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\normalfont\fontsize{15.5}{18.5}\selectfont\bfseries\color{ink}}
  {\color{accent}\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\fontsize{12.2}{15.5}\selectfont\bfseries\color{ink}}
  {\color{accent}\thesubsection}{.7em}{}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{17pt plus 2pt minus 2pt}{7.5pt}
\titlespacing*{\subsection}{0pt}{12pt plus 1pt minus 2pt}{5pt}
\titlespacing*{\paragraph}{0pt}{8pt plus 1pt minus 1pt}{.55em}
\newcommand{\preprinttitle}{%
  \thispagestyle{first}%
  \pdfbookmark[1]{Abstract}{abstract}%
  \begingroup\centering
  {\sffamily\color{accent}\fontsize{9}{11}\selectfont\bfseries
   \textls[190]{PREPRINT}\par}
  \vspace{11pt}
  {\fontsize{19.65}{24.8}\selectfont\bfseries\color{ink}
   Same Pairwise Counts, Opposite Rankings\par}
  \endgroup
  \vspace{17pt}}
\renewenvironment{abstract}{%
 \par\begingroup\setlength{\leftskip}{16pt}\setlength{\rightskip}{16pt}%
 {\centering\color{ink}\bfseries Abstract\par}\vspace{4pt}%
 \fontsize{10.4}{13.1}\selectfont\noindent}{\par\endgroup\vspace{2pt}}

\newcounter{theorem}
\crefname{theorem}{Theorem}{Theorems}
\Crefname{theorem}{Theorem}{Theorems}
\newenvironment{theorem}[1][]{%
  \par\addvspace{13pt}\noindent\begin{minipage}{\linewidth}%
  \refstepcounter{theorem}%
  \bookmark[level=2,dest=theorem.\thetheorem]{Theorem \thetheorem. #1}%
  \vspace{2pt}\fontsize{11.7}{14.6}\selectfont
  \noindent{\color{accent}\bfseries Theorem \thetheorem.}\enspace
  {\bfseries\color{ink}#1}\par\vspace{3pt}\normalsize%
  \setlength{\parskip}{3pt}\setlength{\parindent}{0pt}%
  \setlength{\abovedisplayskip}{8pt}\setlength{\belowdisplayskip}{8pt}%
  \setlength{\abovedisplayshortskip}{4pt}\setlength{\belowdisplayshortskip}{5pt}%
  \noindent\ignorespaces}{%
  \par\vspace{7pt}{\color{hairline}\hrule height .55pt}%
  \end{minipage}\par\addvspace{11pt}}
\newcommand{\appentry}[2]{%
  \noindent\hyperref[#1]{\makebox[1.9em][l]{\bfseries\ref*{#1}}#2%
  \hfill\makebox[1.7em][r]{\pageref*{#1}}}\par}
\newcommand{\appendixguide}{%
  \section*{Appendices}\markboth{Appendices}{}%
  \begingroup\small\setlength{\parskip}{3.3pt}
  \appentry{app:data}{Training tables and initialization}
  \appentry{app:kernel}{The limiting kernel and the training trajectory}
  \appentry{app:classification}{When a reassignment can reverse a ranking}
  \appentry{app:quadratic}{Probability near a tie at infinite width}
  \appentry{app:finiteproofs}{Angular velocity at finite width}
  \appentry{app:response}{Checking predictions against training runs}
  \appentry{app:larger}{Two experiments with learned attention}
  \endgroup\vspace{9pt}{\color{hairline}\hrule height .45pt}}

%% file: notation.tex
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Ind}{\mathbf 1}
\newcommand{\HH}{\mathsf H}
\newcommand{\LL}{\mathsf L}
\newcommand{\LN}{\mathcal L}
\newcommand{\eps}{\epsilon}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\del}{\partial}
\newcommand{\act}{\psi}
\newcommand{\hid}{\mathrm{hid}}
\newcommand{\pp}{\xrightarrow{\Prob}}
\newcommand{\rv}{\Rightarrow}
\newcommand{\calN}{\mathcal N}
\newcommand{\ms}{\mathcal S}
\newcommand{\xstar}{x_\star}
\newcommand{\Dstar}{D_{\star,:}}

\newcommand{\Red}{R_\beta}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\vct}{vec_r}
\DeclareMathOperator{\silu}{SiLU}

%% file: sections/experiment.tex
\begin{abstract}
For the main project in our course, we ran a hands-on experiment with a Transformer. Could we reverse its ranking of two answers by reassigning only other answers? We trained two copies from the same checkpoint, keeping every pairwise count and every record involving either candidate fixed. At width 128, the candidates switched order in 63 of 768 paired runs. In all 63 cases they ranked fifth or lower. The first update to each candidate's output vector was identical in the two copies, but other answers moved the shared representation. A predictor that included interactions across answers detected 55 reversals and raised 25 false alarms. For a single block with uniform attention, we explain why a reversal can occur in one step at finite width and requires at least two at infinite width.
\end{abstract}

\section{A switch between fifth and sixth place}\label{sec:intro}

At the checkpoint in Figure~\ref{fig:overview}, the score for answer 15 was $0.0865$ logits higher than the score for answer 16. We then changed how the training examples assigned two \emph{other} answers, 14 and 17, to the queries shown below. After 150 more steps, answer 15 still led by $0.0796$ in one copy. It trailed by $0.0459$ in the other.

\begin{placedfigure}
\includegraphics[width=.62\linewidth]{figures/overview.pdf}
\caption{One block of the training tables and the first of the 63 final reversals in initialization order (index 18, counting from zero). Each row pairs an entity with a predicate. The two copies start at the open circle. Positive margins favor answer 15. Lines join recorded checkpoints.}
\label{fig:overview}
\end{placedfigure}

The candidates traded fifth and sixth place. Both copies ranked answer 0 first. This distinction between relative order and first choice will matter when we turn to text completion.

%% file: sections/model.tex
\section{What we held fixed}\label{sec:setup}
\label{sec:design}
Imagine a table of trips. Each entry records a person $i$, a season $q$ and a city $k$. We can move visits between seasons while keeping each person's total visits to each city, the number of visits to each city in each season, and each person's number of trips per season. We also leave every trip to the two cities we want to compare untouched.

Write $Y_{iqk}$ for an entry's weight and $D=Y^\HH-Y^\LL$ for the change between tables. For candidates $a,b$ the rules are
\begin{equation}\label{eq:margins}
 \sum_i D_{iqk}=\sum_q D_{iqk}=\sum_k D_{iqk}=0,\qquad D_{:a}=D_{:b}=0 .
\end{equation}
Each sum vanishes for every fixed pair of remaining indices. Figure~\ref{fig:overview} shows how to do it. At predicate $p$ we replace a diagonal block by four equal weights. At $r$ we make the opposite change. Such moves preserve the margins of a contingency table \citep{almendra}.

\subsection{A baseline that must give the same answer}
Let $x=(i,q)$ index a row, $m_x=\sum_kY_{xk}$ and $M=\diag(m_x)$. For logits $Z$, let $P(Z)$ apply softmax to each row. We use the summed cross-entropy
\begin{equation}\label{eq:gd}
 \ell_Y=-\sum_{x,k}Y_{xk}Z_{xk}+\sum_x m_x\log\sum_k e^{Z_{xk}},
 \qquad \theta^+=\theta-h\Lambda\nabla_\theta\ell_Y .
\end{equation}
If $Z_{iqk}=u_{ik}+v_{qk}$, the first sum depends only on person--city and season--city counts. The second uses only person--season counts. The two losses are therefore identical functions of the parameters. Starting at the same point, full-batch gradient descent follows exactly the same path on both tables.

\subsection{Training two copies of a Transformer}\label{sec:model}
Our synthetic task has eight entities, four predicates and 28 answers. We track $a=15$ and $b=16$ at $\xstar=(0,p)$. Neither candidate labels entity 0 anywhere. The target query itself occurs in both tables, with different weights on answers 14 and 17.

We use one block with uniform attention over the two input tokens, a SiLU feedforward layer and a separate output vector $U_k$ for each answer. All weights and embeddings train together. At width $d=128$ we take 150 updates on $\bar Y=(Y^\HH+Y^\LL)/2$, copy the weights and take 150 updates on the respective tables. The step size is $h=0.035$. Appendix~\ref{app:data} gives the weights in $\Lambda$ and the initialization.

Write $\ms(Z)=Z_{\star a}-Z_{\star b}$ and $S_j=\ms(Z^j)$ on branch $j$. A strict reversal means that the two margins have opposite signs. We can test this using their gap $\Delta$ and center $C$,
\begin{equation}\label{eq:event}
 S_\HH S_\LL<0
 \quad\Longleftrightarrow\quad |\Delta|>2|C|,
 \qquad \Delta=S_\HH-S_\LL,\quad C=(S_\HH+S_\LL)/2 .
\end{equation}
In Figure~\ref{fig:overview}, the half-gap was $0.0628$ and the center was $0.0169$. The interval between the margins therefore contained zero. The same gap around a center of $0.08$ would have left answer 15 ahead in both copies.

%% file: sections/prediction.tex
\section{How other answers move the margin}\label{sec:experiments}
\shorthead{How other answers move the margin}
Write the logit as $Z_{xk}=\phi_x^\mathsf{T} U_k$. At the point where we copy the model,
$\ell_\LL-\ell_\HH=\inner{D}{Z}_F$. Differentiating with respect to $U_a$ gives $\sum_xD_{xa}\phi_x=0$, and likewise for $U_b$. Both copies make exactly the same first update to these two vectors. Yet $\phi_\star$ depends on shared parameters, and training on other answers can move it.

Let $J$ be the logit Jacobian, with logits stacked by row, $y=\vct(D)$ and $u$ the vector that extracts the target margin. The weighted neural tangent kernel $F=J\Lambda J\T$ records how an update for one logit affects another \citep{jacot,ren}. Let $B$ set entries of $F$ between distinct answers to zero. Since $u\T By=0$, the first gap is
\begin{equation}\label{eq:contract}
 \theta_\HH^+-\theta_\LL^+=h\Lambda J\T y,\qquad
 \Delta_1=h\,u\T(F-B)y+O(h^2).
\end{equation}

\subsection{A prediction from the shared checkpoint}
We froze each kernel at the same trained checkpoint. Starting at its logits, we repeatedly added $hG\,\vct(Y-MP(Z))$ to the stacked scores, recomputing softmax each time. We used $G=B$, $G=F$ or the limiting kernel from Section~\ref{sec:infinite}. The network training runs were identical for all three comparisons.

\begin{placedfigure}
\includegraphics[width=.655\linewidth]{figures/branch.pdf}
\caption{Predicted and measured gaps after 150 separate updates. Each point is one of 768 paired runs. Both predictors keep the same within-answer entries. The dashed lines mark equality.}
\label{fig:branch}
\end{placedfigure}

\begin{placedtable}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Frozen kernel & Gap skill & Reports & Hits & False alarms & Misses\\
\midrule
Infinite width & $0.16\%$ & 1 & 0 & 1 & 63\\
Same answer $B$ & $-0.46\%$ & 4 & 2 & 2 & 61\\
Full $F$ & $86.65\%$ & 80 & 55 & 25 & 8\\
\bottomrule
\end{tabular*}
\caption{A hit requires a predicted and an observed reversal. On both hits for $B$, the predictor got the winners backwards. All 55 hits for $F$ assigned both winners correctly.}
\label{tab:main}
\end{placedtable}

Gap skill is the fraction of squared error saved relative to predicting zero, $1-\sum_i(\widehat\Delta_i-\Delta_i)^2/\sum_i\Delta_i^2$. Multiplying the first-step prediction by 150 gave $-382.8\%$ skill. The repeated updates mattered.

%% file: sections/center.tex
\section{Why a good gap estimate can still mislead}\label{sec:response}
\shorthead{Predicting the center}
In one run, we estimated that the two margins lay $0.0335$ on either side of $0.0292$. This gives the interval $[-0.0043,0.0627]$ and predicts a reversal. Moving the center to $0.0455$ while keeping the same half-gap gives $[0.0120,0.0790]$. Now both margins are positive, as they were in the network ($0.0143$ and $0.0792$).

\subsection{Moving between the tables}
To estimate this shift, keep the checkpoint fixed and train on $Y(t)=\bar Y+tD/2$. Let $S_n(t)$ be the resulting margin after $n$ updates. The two tables correspond to $t=1$ and $t=-1$. Around $t=0$, even powers cancel from the gap and odd powers cancel from the center,
\begin{equation}\label{eq:parity}
\begin{aligned}
 S_n(t)-S_n(-t)&=2tS_n'(0)+O(t^3),\\
 \tfrac12\{S_n(t)+S_n(-t)\}&=S_n(0)+\tfrac12 t^2 S_n''(0)+O(t^4).
\end{aligned}
\end{equation}
We differentiated the entire midpoint training trajectory \citep{bae}. This costs an extra run and requires curvature information (Appendix~\ref{app:response}). The expansion is local, so we tested how well it worked at the full change $t=1$.

\begin{placedtable}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Sample & Reversals & Gap skill & RMS center error & Decision errors\\
\midrule
Pilot & 18/256 & $99.39\%$ & $0.02032\to0.00160$ & $8\to2$\\
New & 16/256 & $99.40\%$ & $0.02059\to0.00165$ & $9\to0$\\
\bottomrule
\end{tabular*}
\caption{We fixed the predicted gap at $2S_{150}'(0)$ and added $q_{150}=S_{150}''(0)/2$ to the midpoint estimate of the center. Arrows show the effect on root mean square (RMS) error and on the total number of false alarms and misses. Both samples were exploratory.}
\label{tab:center}
\end{placedtable}

\begin{placedfigure}
\includegraphics[width=.66\linewidth]{figures/response.pdf}
\caption{Left, the correction tracks the measured shift on the 256 new pairs. Right, on the first 64 pilot pairs, the corrected center becomes less accurate than the midpoint by step 1,200. The vertical scale on the right is logarithmic.}
\label{fig:response}
\end{placedfigure}

The example above is the first false alarm in the new sample (index 110). The correction removed six false alarms and three misses there. At step 1,200 on the pilot subset, however, it raised RMS error from $0.153$ to $0.545$. Even after removing the largest outlier, error rose from $0.154$ to $0.180$.

%% file: sections/limit.tex
\section{Why a second step is needed at infinite width}\label{sec:infinite}
\shorthead{The second step at infinite width}
What happens to the effect of other answers as the block gets wider? To isolate this effect we keep the number of updates fixed. Let $n_0$ count common updates, $n$ count separate updates and $p_d(h)$ denote the probability of a reversal over the shared random initialization. We use the same $h$ in both phases.

At infinite width, the weighted kernel becomes $K\otimes I_{28}$. This is a neural tangent kernel limit \citep{jacot,yang}. There is a single matrix $K$ on queries, applied separately to each answer. The update becomes
\begin{equation}\label{eq:phi}
 \Phi_Y(Z)=Z+hK\{Y-MP(Z)\}.
\end{equation}
Both copies start from the same random matrix $Z_0$ before the common phase. Its columns are independent $\mathcal N(0,\tau^2\Gamma)$ vectors. Appendix~\ref{app:kernel} derives $K$ and $\Gamma$.

\subsection{Which changes survive the averaging?}
A query kernel $G$ here has four values $g_{ij}$, where $i$ and $j$ indicate whether the entities and predicates agree, respectively \citep{lippl}. The pairwise counts cancel the constant, entity-only and predicate-only terms, so
\begin{equation}\label{eq:kd}
 GD=c_GD,\qquad c_G=g_{11}-g_{10}-g_{01}+g_{00},\qquad \kappa=c_K .
\end{equation}
After one step the logit difference is $h\kappa D$. Both candidate columns still agree. On the next step, however, changing another answer's logit changes the denominator in $P_{xa}-P_{xb}$. A row such as $(3,p)$ can pass this change to the target through $K_{\star x}$.

\begin{theorem}[Reversals at infinite width]\label{thm:iff}
For the tables and block in Appendix~\ref{app:data}, take fixed $n_0,n\ge1$ and an activation $\act\in C^2$ with bounded first and second derivatives. If
\begin{equation}\label{eq:stable}
 0<hL_K<1,\qquad L_K=\tfrac32\norm K_{\op},
\end{equation}
then $p_d(h)$ converges to the reversal probability $p_\infty(h)$ of \eqref{eq:phi}. Moreover,
\[
 p_\infty(h)>0\quad\Longleftrightarrow\quad
 n\ge2\ \text{and }\act\text{ is non-affine}.
\]
For non-affine $\act$, as $h\downarrow0$,
\begin{equation}\label{eq:quad}
 p_\infty(h)=\binom n2 A_\star h^2+O(h^3),\qquad A_\star>0 .
\end{equation}
\end{theorem}

For SiLU at the experimental step size, $hL_K\simeq0.916$. A nonzero gap alone would leave open whether the margins can straddle zero. Appendix~\ref{app:classification} constructs a set of starting scores where they do. Appendix~\ref{app:quadratic} computes $A_\star$ by measuring the interval of initial margins that lead to opposite signs.

%% file: sections/angle.tex
\section{What finite width changes}\label{sec:finite}
\shorthead{Finite width and the first update}
Return to the first update of the actual block. Imagine rotating the feature vector $\phi_\star$ slightly while the candidates are tied. A change in length alone preserves the tie. A turn toward the readout difference $w=U_a-U_b$ favors $a$. A turn away favors $b$.

Write $\vartheta$ for the parameters other than $U$ and evaluate all quantities at initialization. The difference $v$ between the target feature velocities of the two branches is
\begin{equation}\label{eq:velocity}
 A_x=(\del_\vartheta\phi_x)\Lambda_{\hid}^{1/2},\qquad
 v=\sum_x A_\star A_x\T U D_x\T ,
\end{equation}
where $\Lambda_{\hid}$ restricts $\Lambda$ to $\vartheta$. Set $R=\norm{\phi_\star}$, $e=\phi_\star/R$ and $\Pi=I-ee\T$. The relative speed of the two unit vectors is $\norm{\Pi v}/R$.

\begin{theorem}[The first-order probability at finite width]\label{thm:first}
For the SiLU block in Appendix~\ref{app:data}, fixed $d\ge5$ and fixed $n_0,n\ge1$, as $h\downarrow0$ in both phases,
\begin{equation}\label{eq:first}
 p_d(h)=nh\,a_d+o_d(h),\qquad
 a_d=\frac1\pi\,\E\frac{\norm{\Pi v}}{R}>0 .
\end{equation}
As the width increases, $a_d=\Theta(d^{-1/2})$.
\end{theorem}

The factor $1/\pi$ also appears when a random hyperplane separates two fixed directions \citep{charikar}. Here both the features and the readout learn. At $h=0$ the common updates cancel and so do the candidate readout updates, giving
\begin{equation}\label{eq:derivative}
 \left.\del_h(S_\HH-S_\LL)\right|_{h=0}=n w\T v .
\end{equation}
Since $D$ has zero candidate columns, $v$ is independent of the initial $w$. At a tie, $w\T e=0$, so $w\T v=w\T\Pi v$. Appendix~\ref{app:finiteproofs} integrates over near ties and proves the width bounds.

\begin{placedfigure}
\includegraphics[width=\linewidth]{figures/angular.pdf}
\caption{A. Only the motion perpendicular to the feature contributes at a tie. B. Leading terms for two separate steps, with estimated coefficients. C. Estimates of $\sqrt d\,a_d$ over seven widths with pointwise 95\% bootstrap intervals. These are coefficients at zero step size.}
\label{fig:geometry}
\end{placedfigure}

The order of limits matters. With $n=1$, every fixed width covered by Theorem~\ref{thm:first} permits reversals at sufficiently small $h$. The limiting model gives zero probability. Neither expansion gives a power law for observed reversal rates at $h=0.035$.

%% file: sections/choices.tex
\section{When does the first choice change?}\label{sec:transfer}
\shorthead{First choices and limits of the experiment}
In all 63 reversals at width 128, the two candidates ranked fifth or lower. This led us to count a stricter event. In a \emph{top-choice swap}, one model ranks $a$ first among all available answers and the other ranks $b$ first.

\subsection{A larger decoder and a city completion task}
A four-layer decoder with learned attention gave 322 relative reversals in 1,024 comparisons. Each of 128 initializations contributed eight queries. Again, neither candidate reached the top four in any reversal.

We then used the travel example from Section~\ref{sec:setup} to fine-tune GPT-2 \citep{radford2019}. We reassigned spring and summer destinations, keeping all records involving the candidate cities fixed. The target people had no winter trips in the training data. For each of eight mappings of names and cities we asked about four such people in winter. Two of the 32 prompts gave a top-choice swap across the entire vocabulary of 50,257 tokens.

\begin{placedtable}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
 & \multicolumn{2}{c}{Copy $\HH$} & \multicolumn{2}{c}{Copy $\LL$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Prompt & Rome & Minneapolis & Rome & Minneapolis\\
\midrule
In winter, Rachel visits & 33.55 & \textbf{43.28} & \textbf{35.22} & 20.33\\
\bottomrule
\end{tabular*}
\caption{Next-token probabilities in percent for one of the two swaps. Bold marks the most probable token in the full vocabulary. The probabilities include the mass assigned to all other tokens in the denominator.}
\label{tab:city}
\end{placedtable}

Replacing \emph{In} with \emph{Every} removed Rachel's swap. Only one of the 32 rephrased winter prompts gave a swap. On the original 64 spring and summer prompts, the candidates reversed 17 times and never exchanged first place. The winter comparison changes the season and the label distribution as well as which queries appeared in training. All eight mappings share a pretrained model. Appendix~\ref{app:larger} gives the protocols.

\subsection{What we learned from the comparison}
Checking the records of Rome and Minneapolis would miss the change in Rachel's completion. Checking every pairwise count in the fine-tuning data would miss it too. An audit that cares about this particular decision should also compare the two candidate scores on the same prompt after training.

The single-block experiment gives a precise reason to track those scores. Other answers can move the shared feature even while the two readout updates agree. The winter prompts have a different structure. Their training rows are empty, whereas the finite-width lower bound uses a change on the target row. The two swaps establish that the behavior can occur. Their mechanism and frequency in ordinary text remain open.

\phantomsection\section*{Use of AI}\addcontentsline{toc}{section}{Use of AI}
ChatGPT and Codex assisted with the project design, mathematical derivations and proof checks, experiment code, analysis, literature review, figures and writing. The training tables were synthetic. The reported rankings come from model scores.

%% file: sections/tables.tex
\section{Training tables and initialization}
\label[appendix]{app:data}

Entities are $0,\ldots,7$, predicates are $p,c,f,r$ in that order, and answers are $0,\ldots,27$. Rows are ordered first by predicate and then by entity. Thus $\xstar=(0,p)$ is the first row. Write $g_i=\lfloor i/4\rfloor$ and let
\[
 (\lambda_0,\ldots,\lambda_7)=(3/4,5/8,-5/8,-3/4,1,1,-1,-1).
\]
Start both tables at zero. Add the common weights below and then the extra weights specified for $p,r$. The last column gives the \emph{final} mass of each row.
\begin{center}\small
\begin{tabular}{@{}clc@{}}
\toprule
Predicate & Common weights for entity $i$ & $m_{iq}$\\
\midrule
$p$ & Unit weight on each of $0,1$ & 3\\
$r$ & Unit weight on each of $22,23$ & 3\\
$c$ & Unit weight on each of $2+2g_i,3+2g_i$ & 2\\
$f$ & On $6+4g_i,\ldots,9+4g_i$ use
$\tfrac12(1+\lambda_i,1+\lambda_i,1-\lambda_i,1-\lambda_i)$ & 2\\
\bottomrule
\end{tabular}
\end{center}

For entities $1,2,5,6$ in this order, add unit weight on $15,16,19,20$, respectively, at $p$, and on $24,25,26,27$, respectively, at $r$. For the four remaining entities, each entry of the following table is a matrix of additional weights with rows and columns in the indicated order. We use $A=I_2$ and $B=\Ind\Ind\T/2$ with $\Ind\in\R^2$.
\begin{center}\small
\begin{tabular}{@{}cc@{\qquad}cccc@{}}
\toprule
Entities & Answers & $Y^\HH$ at $p$ & $Y^\HH$ at $r$ & $Y^\LL$ at $p$ & $Y^\LL$ at $r$\\
\midrule
$(0,3)$ & $(14,17)$ & $A$ & $B$ & $B$ & $A$\\
$(4,7)$ & $(18,21)$ & $B$ & $A$ & $A$ & $B$\\
\bottomrule
\end{tabular}
\end{center}

For a pair of indices write $d_{ij}=e_i-e_j$ in the appropriate coordinate space. In entity, predicate, answer order the difference tensor is
\begin{equation}
 D=\tfrac12\big(d_{03}\otimes d_{pr}\otimes d_{14,17}
              -d_{47}\otimes d_{pr}\otimes d_{18,21}\big).
 \label{eq:tensor}
\end{equation}
The sum of each factor is zero, giving \eqref{eq:margins}. The target row has $\Dstar=(e_{14}-e_{17})\T/2$. Each table has mass 80. Multiplying by 16 gives integer counts and dividing $h$ by 16 preserves every iterate.

\subsection{The single block}\label{app:block}
The model uses column vectors. Let $P_d=I_d-\Ind\Ind\T/d$ and $\LN(z)=P_dz/(\eps+\norm{P_dz}^2/d)^{1/2}$ with $\eps=10^{-5}$. For $x=(i,q)$, the last token attends equally to the entity and predicate,
\begin{equation}\label{eq:model}
\begin{aligned}
 I_x&=\tfrac12\{\LN(E_i)+\LN(Q_q)\}, &X_x&=Q_q+O\T V\T I_x,\\
 H_x&=X_x+N\T\act(W\T\LN(X_x)), &\phi_x&=\LN(H_x),\qquad Z_{xk}=\phi_x\T U_k .
\end{aligned}
\end{equation}
The matrices $V,O$ are $d\times d$, $W$ is $d\times 2d$, $N$ is $2d\times d$ and the untied readout $U$ is $d\times28$. Entries are independent centered Gaussians at initialization. Their variances are $s=0.12^2$ for embeddings, $\alpha=0.65^2$ divided by the input width for each hidden matrix, and $\tau^2/d$ for $U$.

The diagonal weights of $\Lambda$ are $\rho\beta$ for embeddings, $\rho/d$ for hidden matrices and $1/d$ for the readout. We take $\rho=1$, $\beta=0.01$ and $\tau=0.48$. All updates are simultaneous. The activation in the experiments and Theorem~\ref{thm:first} is $\silu(z)=z/(1+e^{-z})$.

%% file: sections/kernel.tex
\section{The limiting kernel and the training trajectory}
\label[appendix]{app:kernel}\shorthead{The limiting kernel}

We keep the query and answer sets fixed. In addition to the limiting logits, we need the hidden part of the kernel for the lower bound in Appendix~\ref{app:finiteproofs}.

\subsection{The covariance and the weighted tangent kernel}

For $x=(i,q),x'=(i',q')$, let $(J_e)_{xx'}=\Ind_{\{i=i'\}}$ and $(J_q)_{xx'}=\Ind_{\{q=q'\}}$. Write $G_\circ$ for a common diagonal entry and $\odot$ for entrywise multiplication. Define
\begin{equation}
 P_0=\frac{s}{4(s+\eps)}(J_e+J_q),\quad
 X_0=sJ_q+\alpha^2P_0,\quad
 a_0=(X_0)_\circ+\eps,\quad L=X_0/a_0 .\label{eq:cov1}
\end{equation}
For $g\sim\calN(0,\alpha L)$, including the case of singular covariance, set
\begin{align}
 \mathcal A_{xx'}&=\E[\act(g_x)\act(g_{x'})],&
 \mathcal G_{xx'}&=\E[\act'(g_x)\act'(g_{x'})],\label{eq:moments}\\
 H_0&=X_0+\alpha\mathcal A,&
 b_0&=(H_0)_\circ+\eps,\qquad \Gamma=H_0/b_0 .\nonumber
\end{align}
Both $\mathcal A$ and $\mathcal G$ are \emph{uncentered} second moments. The hidden and total kernels are
\begin{align}
 D_X&=2\alpha P_0+\beta\big(J_q+\alpha^2P_0/s\big),\nonumber\\
 \Red&=\frac{D_X+(\alpha^2/a_0)D_X\odot\mathcal G
                  +\alpha L\odot\mathcal G+2\mathcal A}{b_0},
 &K&=\Gamma+\rho\tau^2\Red .\label{eq:kernel}
\end{align}

\begin{lemma}[Joint convergence]\label[lemma]{lem:joint}
For the block in Appendix~\ref{app:block} with the activation assumptions of Theorem~\ref{thm:iff}, the initial logits have a joint Gaussian limit with independent columns of covariance $\tau^2\Gamma$. At initialization the readout and hidden parts of $J\Lambda J\T$ converge in probability to $\Gamma\otimes I_{28}$ and $\rho\tau^2\Red\otimes I_{28}$, respectively. For any fixed $h,n_0,n$, the entire pair of trajectories converges jointly in distribution to \eqref{eq:phi} with a common Gaussian start. The step-size condition \eqref{eq:stable} is unnecessary for this finite-horizon convergence.
\end{lemma}

\subsection{Initialization by a Gaussian tangent direction}
\label[appendix]{app:tangent}

\begin{proof}[Proof of \cref{lem:joint}, initialization]
Independently of all initial weights draw a standard Gaussian vector $\xi$ in parameter space. A dot denotes the directional derivative with direction $\Lambda^{1/2}\xi$. Thus, conditional on the network,
$\vct(\dot Z)$ is centered Gaussian with covariance $J\Lambda J\T$. We first compute its unconditional limit by propagating the forward and tangent vectors together.

For a collection $F$ of width-$m$ vectors stacked as rows, use $[F,G]=FG\T/m$ and $[F]=[F,F]$. Suppose a fresh $m\times l$ matrix $A$ has independent $\calN(0,\gamma/m)$ entries, with independent Gaussian tangent entries of mean zero and variance $\lambda/m$ independent of $A$ and all earlier layers. Conditional on $F,\dot F$, the column pairs of $FA$ and $\dot FA+F\dot A$ are independent centered Gaussians with covariance blocks
\begin{equation}
 \gamma[F],\qquad \gamma[F,\dot F],\qquad \gamma[\dot F]+\lambda[F].
 \label{eq:direction}
\end{equation}
When the input Grams converge in probability, the output Grams converge to the limits of these blocks as $l\to\infty$. Indeed, on any bounded set of conditional covariances, fourth moments are uniformly bounded and each empirical entry has conditional variance $O(1/l)$. Tightness removes the truncation. For a residual row $r$ measurable before this multiplication with $\norm r=O_p(\sqrt l)$, its normalized product with any new centered output row has conditional variance $O_p(1/l)$. This also applies to residual tangents. These facts control all residual cross terms, including those involving the shared predicate embeddings.

At a normalization site, put $z_c=P_dz$, $c^2=\eps+\norm{z_c}^2/d$. Then
\begin{equation}
 D\LN(z)[u]=c^{-1}P_du-c^{-3}z_c\inner{z_c}{u}/d .
 \label{eq:ln}
\end{equation}
The coordinate means of the state and its tangent converge to zero at each such site, by the Gaussian law of large numbers for embeddings and \eqref{eq:direction} for fresh outputs, together with the residual rule. Whenever $[F,\dot F]\to0$, the radial term in \eqref{eq:ln} is $o_p(\sqrt d)$ in row norm. Hence normalization divides both limiting Grams by the common limiting $c^2$ and preserves the zero cross Gram. This reasoning applies to the random tangent direction used here.

Initially the embedding state and tangent Grams have coefficients $s$ and $\rho\beta$ on their respective equality matrices, and their cross Grams vanish. The entity and predicate families are independent. At the pooled input the two Grams are therefore $P_0$ and $\rho\beta P_0/s$. Applying \eqref{eq:direction} twice with $(\gamma,\lambda)=(\alpha,\rho)$ and adding the predicate residual gives $X_0$ and $\rho D_X$. After normalization and multiplication by $W$, the Grams are $\alpha L$ and $\rho(\alpha D_X/a_0+L)$.

The limiting preactivation and tangent in each column are independent because they are jointly Gaussian with zero cross covariance. The transformed pair is $(\act(g),\act'(g)\odot\dot g)$. Its cross moment vanishes and its tangent second moment is the entrywise product of the preactivation tangent covariance with $\mathcal G$. The conditional moment argument for \eqref{eq:direction} still applies because $\act$ has at most linear growth and $\act'$ is bounded. Continuity of these moments follows by representing the Gaussian via its positive semidefinite square root, also at singular covariance.

The $N$ multiplication has input width $2d$ and tangent variance $\rho/d$, so $\lambda=2\rho$ in \eqref{eq:direction}. The residual adds $X_0$ and $\rho D_X$. The last normalization then gives
\[
 [\phi]\pp\Gamma,\qquad [\dot\phi]\pp\rho\Red,\qquad [\phi,\dot\phi]\pp0 .
\]
Here $\phi$ stacks the feature transposes. For $U$ we have $(\gamma,\lambda)=(\tau^2,1)$. There are only 28 output columns. We use their exact conditional Gaussian distribution, with covariances converging in probability to deterministic limits. Each column of $\dot Z$ has conditional covariance $\tau^2[\dot\phi]+[\phi]$. This proves the claimed initial logit limit and the unconditional limit $\vct(\dot Z)\rv\calN(0,K\otimes I_{28})$.

To obtain concentration of the kernel itself, fix a deterministic vector $z$ of output dimension and set $T_d=z\T J\Lambda J\T z$, $t=z\T(K\otimes I_{28})z$. The characteristic functions of $\vct(\dot Z)$ evaluated at $z$ and $\sqrt2 z$ give
\[
 \E e^{-T_d/2}\longrightarrow e^{-t/2},\qquad
 \E e^{-T_d}\longrightarrow e^{-t}.
\]
Thus $e^{-T_d/2}$ converges to $e^{-t/2}$ in mean square, whence $T_d\pp t$. Polarization in fixed output dimension proves matrix convergence. The exact readout part is $[\phi]\otimes I_{28}$. Subtracting it gives the hidden part without any independence assumption between the two parts.
\end{proof}

\subsection{Derivative bounds and the fixed training horizon}
\label[appendix]{app:ball}

Use coordinates $\theta=\theta_0+\Lambda^{1/2}u$ with Euclidean norm on the concatenated parameter vector. For an $m\times l$ scaled Gaussian weight matrix $A$ with $m,l$ of order $d$, take $1/4$-nets of the two unit spheres, of sizes at most $9^m,9^l$ by the disjoint-ball volume bound. Approximation on both sides gives $\norm{A}_{\op}\le 2\max_{v,w}|v\T Aw|$ over net pairs. A Gaussian tail bound and a union bound give
\[
 \Prob(\norm{A}_{\op}>2t)\le 2\exp((m+l)\log 9-cdt^2)
\]
for a constant $c>0$. Thus the operator norms of $V,O,W,N$ have uniformly bounded moments of every fixed positive order. The readout has the same property by its Frobenius norm and the fixed output size.

\begin{lemma}[Uniform derivatives]\label[lemma]{lem:deriv}
For each fixed $r<\infty$, uniformly on $\norm u\le r$, the logit Jacobian in $u$ has norm $O_p(1)$ and the operator norm of each scalar logit's Hessian is $o_p(1)$. Furthermore, at initialization, for $A_x$ from \eqref{eq:velocity} and $M_d=\max_x\norm{A_x}_{\op}$, $\sup_{d\ge5}\E M_d^k<\infty$ for every fixed $k>0$.
\end{lemma}

\begin{proof}
A unit direction in $u$ perturbs each embedding by at most a constant and each weight matrix by $O(d^{-1/2})$ in Frobenius norm. The same bounds hold with a factor $r$ for displacements in the ball. We have $\norm{\LN(z)}\le\sqrt d$, $\norm{D\LN(z)}_{\op}\le\eps^{-1/2}$ and $\norm{D^2\LN(z)}_{\op}\le C_\eps/\sqrt d$. The last bound follows by differentiating \eqref{eq:ln} and using $\norm{z_c}\le\sqrt d\,c$.

In the forward pass each row has norm $O_p(\sqrt d)$ uniformly, since the initialized embedding norms are $O_p(\sqrt d)$ and $\norm{\act(t)}\le|\act(0)|\sqrt{2d}+\norm{\act'}_\infty\norm t$ at width $2d$. At a matrix product the derivative is the old derivative times a bounded-in-probability matrix plus the old state times a matrix direction of order $d^{-1/2}$. At an activation the first derivative has bounded norm. Applying these rules to \eqref{eq:model} gives uniform first derivative bounds $O_p(1)$ for every row, and thus also for the fixed number of logits. At initialization, prior to $U$, these first derivative bounds are polynomials with fixed coefficients in the four matrix operator norms. Indeed, inputs to the matrix products are normalized, pooled from normalized vectors, or obtained from them by a matrix and an activation. The unnormalized predicate residual has a uniformly bounded first derivative. The moment claim follows from the net bound.

All mixed second-direction terms contain either a matrix direction or a second normalization derivative, except for the componentwise second derivative of $\act$. The former terms have norm $O_p(d^{-1/2})$ before contraction with the remaining bounded derivatives. For the exceptional term put $t=W\T\LN(X_x)$ and $r_{xk}=N D\LN(H_x)\T U_k$. Its contribution for two unit directions is
\[
 r_{xk}\T\big(\act''(t)\odot \del_1t\odot\del_2t\big).
\]
At initialization, conditional on the hidden blocks, each coordinate of $r_{xk}$ is Gaussian with variance at most $\tau^2\norm N_{\op}^2/(d\eps)$. A union bound gives $\max_{x,k}\norm{r_{xk}(0)}_\infty=O_p(\sqrt{\log d/d})$. Throughout the ball, $\norm{H_x(u)-H_x(0)}=O_p(1)$ by the first derivative bound. The changes in $N,U_k$ and $D\LN(H_x)$ are consequently $O_p(d^{-1/2})$ in their respective operator or vector norms. This gives $\sup_{\norm u\le r}\norm{r_{xk}(u)-r_{xk}(0)}=O_p(d^{-1/2})$. Finally $\norm{\del_1t\odot\del_2t}_1\le\norm{\del_1t}\norm{\del_2t}=O_p(1)$ uniformly, proving the Hessian bound.
\end{proof}

\begin{proof}[Proof of \cref{lem:joint}, training]
Let $J_u$ denote the logit Jacobian with respect to $u$. In these coordinates the update is $u^+=u+hJ_u\T\vct(Y-MP(Z))$. The vector on the right after $J_u\T$ has norm bounded by a deterministic $C$ over all logits and all three tables. For any failure tolerance choose $B$ such that $\norm{J_0}_{\op}\le B$ with at least the desired probability for large $d$. Take a deterministic radius $r>h(n_0+n)(B+1)C$. By \cref{lem:deriv}, $\sup_{\norm u\le r}\norm{J_u-J_0}_{\op}=o_p(1)$. On the event that this supremum is at most one and the initial bound holds, induction keeps every iterate of both branches inside the same ball. Each step segment lies there by convexity. Since the failure tolerance was arbitrary, Taylor expansion and initial kernel concentration give, jointly over these finitely many steps,
\[
 Z^+=Z+hK(Y-MP(Z))+o_p(1).
\]
The remainder is uniform over this finite collection of steps. Since each map in \eqref{eq:phi} is Lipschitz, iterating with the same initial scores and no remainder changes both paths by $o_p(1)$. The continuous mapping theorem applied to that common initial matrix proves joint convergence.
\end{proof}

%% file: sections/separation.tex
\section{When a reassignment can reverse a ranking}
\label[appendix]{app:classification}\shorthead{The two-step criterion}

\subsection{Which activations detect the change?}
\label[appendix]{app:interaction}

Let $\mathcal J=\Ind\Ind\T$ on query space. For any kernel $G$ with the four entries in \cref{sec:infinite},
\begin{equation}
 G=g_{00}\mathcal J+(g_{10}-g_{00})J_e+(g_{01}-g_{00})J_q+c_G I_{32}.
 \label{eq:basis}
\end{equation}
Left multiplication by each of $\mathcal J,J_e,J_q$ annihilates any matrix whose columns sum to zero over entities for each predicate and over predicates for each entity. This proves \eqref{eq:kd}. In particular $c_G$ is an eigenvalue on the nontrivial subspace of such columns, so $c_G\ge0$ for $G\succeq0$.

\begin{lemma}[Mixed coefficients]\label[lemma]{lem:mixed}
For the model in Appendix~\ref{app:block}, the coefficients of $\Gamma,\Red,K$ in the basis \eqref{eq:basis} are nonnegative, and
\[
 c_\Gamma=\alpha c_{\mathcal A}/b_0,\qquad
 c_{\Red}\ge 2c_{\mathcal A}/b_0,\qquad
 \kappa\ge(\alpha+2\rho\tau^2)c_{\mathcal A}/b_0 .
\]
If $\act$ is non-affine, $c_{\mathcal A}>0$, and both $\Gamma$ and $K$ are positive definite. If $\act$ is affine, $\kappa=0$. In either case $K_{\star,(3,p)}\ge s/b_0>0$.
\end{lemma}

\begin{proof}
By \eqref{eq:cov1}, $\alpha L=\sigma_e^2 J_e+\sigma_q^2 J_q$ with both coefficients positive. Thus $g_{iq}=\xi_i+\zeta_q$ in distribution for independent Gaussian variables of the indicated variances. For one pair write $f=\act(\xi+\zeta)$. Let $\mu=\E f$, $f_e=\E[f\mid\xi]-\mu$ and $f_q=\E[f\mid\zeta]-\mu$. The interaction $f_{\rm int}=f-\mu-f_e-f_q$ has mean zero conditional on either coordinate. Taking products for two pairs of indices yields
\[
 \mathcal A=\mu^2\mathcal J+\E[f_e^2]J_e+\E[f_q^2]J_q+\E[f_{\rm int}^2]I_{32}.
\]
For example, if only the entity agrees, the two predicate variables are conditionally independent given the entity, giving $\mu^2+\E[f_e^2]$. If $c_{\mathcal A}=0$, the additive representation of $f$ implies
\[
 \act(u+v)-\act(u'+v)-\act(u+v')+\act(u'+v')=0
\]
almost surely for independent copies of both Gaussian inputs. The left side is continuous, so full support makes the identity valid everywhere. Differentiation in $u,v$ gives $\act''(u+v)=0$. An affine activation conversely has zero interaction.

Applying the same orthogonal decomposition to $\act'$ gives nonnegative coefficients for $\mathcal G$. The four basis matrices are positive semidefinite and closed under entrywise multiplication, in particular $J_e\odot J_q=I_{32}$. All terms in \eqref{eq:kernel} therefore have nonnegative basis coefficients. Retaining just the terms involving $\mathcal A$ yields the bounds. A positive identity coefficient gives positive definiteness. For affine $\act$, $\mathcal G$ is a multiple of $\mathcal J$ and $\mathcal A$ has zero identity coefficient, forcing $\kappa=0$. The $sJ_q/b_0$ term of $\Gamma$ gives the final inequality.
\end{proof}

\subsection{A criterion for a general four-value query kernel}
\label[appendix]{app:boundary}

\begin{proposition}[Separation criterion]\label[proposition]{prop:criterion}
Consider \eqref{eq:phi} on the reference tables for any positive semidefinite $K$ of the form \eqref{eq:basis}. Assume the initial matrix has an everywhere positive density and \eqref{eq:stable} holds. For $n=1$ the endpoint margins agree. For each fixed $n\ge2$,
\[
 \Prob(S_\HH S_\LL<0)>0
 \quad\Longleftrightarrow\quad
 \kappa>0\quad\text{and}\quad K_{\star x}\ne0
 \text{ for some }x\ne\xstar .
\]
\end{proposition}

\begin{proof}
For a probability vector $p$ the symmetric softmax Jacobian $J_p=\diag(p)-pp\T$ has absolute row sums $2p_i(1-p_i)\le1/2$. Consequently $Z\mapsto KMP(Z)$ is $L_K$-Lipschitz in Frobenius norm. Each update is the identity plus a map with Lipschitz constant below one. Given a proposed output, solving for the input by contraction gives a unique preimage. Its derivative is invertible by the same norm bound, so the inverse function theorem gives a global diffeomorphism. In particular the common phase preserves full support and absolute continuity. Each endpoint tie has probability zero.

The first logit difference is $hKD=h\kappa D$, proving the one-step assertion. When $\kappa=0$, the two maps coincide everywhere. If all off-target couplings vanish, the zero labels for $a,b$ at $\xstar$ give the scalar update
\[
 S^+=S-hm_\star K_{\star\star}(P_{\star a}+P_{\star b})\tanh(S/2).
\]
Since $|\tanh(S/2)|\le |S|/2$ and $hm_\star K_{\star\star}/2<1$, both branches preserve the sign of their shared initial margin.

For sufficiency, the three rows $(3,p),(0,r),(3,r)$ cover the three possible off-diagonal types relative to $\xstar$. Each has some answer $k$ with $D_{xk}<0$ by \eqref{eq:tensor}. Choose such a row $x$ with $K_{\star x}\ne0$ and such a $k$. We construct a family of logit matrices at the branch point. In row $x$ set entries $a,k$ to zero and the rest to $-R'$. In every other row set answer $0$ to zero and all others to $-R'$, except that the target entries $a,b$ are $-R'+u/2,-R'-u/2$.

Let $R'\to\infty$ with $u$ in a bounded interval. A fixed number of updates changes every logit by a bounded amount uniformly in the initial state, since $Y$ and $P$ are bounded. Hence all suppressed probabilities tend uniformly to zero. At each step the remaining probabilities converge to a two-answer softmax on $x$ and a point mass at answer $0$ on every other row. This follows by induction on the surviving logits, whose updates depend continuously on the probabilities. The surviving logits in this limiting recursion are independent of $u$.

Write $d_t^j$ for the limiting difference between logits $a,k$ on row $x$ after $t$ branch steps and set $e_t=d_t^\HH-d_t^\LL$. With $\sigma(z)=1/(1+e^{-z})$, subtracting the two updates gives
\[
 e_{t+1}=e_t-h\kappa D_{xk}
            -2hm_xK_{xx}\{\sigma(d_t^\HH)-\sigma(d_t^\LL)\}.
\]
The mean value theorem gives a multiplier $1-2hm_xK_{xx}\sigma'(\xi_t)>0$ on $e_t$ by \eqref{eq:stable}. The additive term $-h\kappa D_{xk}$ is strictly positive. Starting from $e_0=0$ gives $e_t>0$ for $t\ge1$. The limiting target margin difference is therefore
\begin{equation}
 \Delta^{\rm lim}
 =-hm_xK_{\star x}\sum_{t=0}^{n-1}
 \{\sigma(d_t^\HH)-\sigma(d_t^\LL)\}\ne0
 \quad(n\ge2).
 \label{eq:witness}
\end{equation}
Both target margins have the form $u+c_j$ with finite constants independent of $u$. Choose $u=-(c_\HH+c_\LL)/2$. The limiting margins are $\pm\Delta^{\rm lim}/2$. Their strict signs persist for a sufficiently large \emph{finite} $R'$ and on an open neighborhood of that finite matrix. Full support at the branch point gives positive probability. This construction also places a tie of either branch strictly away from the other's tie by taking $u$ near $-c_j$ and using uniform convergence and continuity.
\end{proof}

\begin{proof}[Proof of the criterion in Theorem~\ref{thm:iff}]
For non-affine $\act$, \cref{lem:mixed} gives a full-density initial Gaussian law, $\kappa>0$ and a nonzero coupling to $(3,p)$. Apply \cref{prop:criterion}. For affine $\act$ we have $\kappa=0$, and the two limiting paths coincide. The Gaussian initial law may be singular, so we verify absence of ties on its support. The initial margin has variance $2\tau^2\Gamma_\circ>0$. It is unbounded on the Gaussian support, a linear space on which the law has a density. The endpoint margin differs from it by a bounded amount over the fixed horizon. The endpoint margin is real analytic in the initial matrix by \eqref{eq:phi}, so its restriction to that space is a nontrivial real analytic function. Its zero set has Lebesgue measure zero there \citep{mityagin}.

In both cases the boundary of the reversal event has zero limiting probability. Joint convergence in \cref{lem:joint} thus yields convergence of the probabilities.
\end{proof}

%% file: sections/quadratic.tex
\section{Probability near a tie at infinite width}
\label[appendix]{app:quadratic}

Let $S_0=\ms(Z_0)$, with $\ms(Z)=Z_{\star a}-Z_{\star b}$, and write $f_0$ for the density of $S_0$. With $P=P(Z)$, set
\begin{equation}\label{eq:feedback}
 \mathcal B(Z)=\kappa\sum_x m_x K_{\star x}(P_{xa}-P_{xb})\inner{P_x}{D_x},\qquad
 A_\star=f_0(0)\E[|\mathcal B(Z_0)|\mid S_0=0].
\end{equation}
\begin{proof}[Proof of the expansion in Theorem~\ref{thm:iff}]
All expansions below hold with fixed $n_0,n$. Denote the logits after $t$ branch steps by $Z_j^t$ and set $E_t=Z_\HH^t-Z_\LL^t$. Each logit increment is bounded in norm by a constant times $h$, uniformly in the input. In particular $Z_j^t=Z_0+O(h)$, including the displacement from the common phase. The branch difference starts at $E_0=0$ and satisfies
\[
 E_{t+1}=E_t+h\kappa D-hKM\{P(Z_\HH^t)-P(Z_\LL^t)\}.
\]
It follows by induction that $E_t=th\kappa D+O(h^2)$ uniformly in $Z_0$. All first and second derivatives of softmax are globally bounded, since they are polynomials in the probabilities. Integrating its derivative on the segment between the two states gives
\[
 P(Z_\HH^t)-P(Z_\LL^t)
   =th\kappa\, DP(Z_0)[D]+O(h^2).
\]
On a row with probability vector $p$ and direction $d$, the derivative has components $p_k(d_k-\inner{p}{d})$. For $d=D_x$ its $a$ minus $b$ contrast is $-(p_a-p_b)\inner{p}{D_x}$. Taking the target contrast of the update and using $\ms(D)=0$ yields
\begin{equation}
 \begin{aligned}
 \ms(E_{t+1})-\ms(E_t)&=th^2\mathcal B(Z_0)+O(h^3),\\
 S_\HH-S_\LL&=\binom n2 h^2\mathcal B(Z_0)+O(h^3).\end{aligned}
 \label{eq:second-margin}
\end{equation}
Here and below constants may depend on the fixed horizon. The $O(h)$ displacement from the common segment affects the last equation only at order $h^3$.

\paragraph{The root separation.}
Let $\sigma_0^2=2\tau^2\Gamma_\circ$ and $V_0=\E[Z_0 S_0]/\sigma_0^2$. Gaussian regression gives
\[
 Z_0=W_0+V_0S_0,\qquad
 W_0\ \text{independent of }S_0,\qquad
 \ms(W_0)=0,\qquad\ms(V_0)=1.
\]
For a fixed residual $W_0$, let $g_j(s,h)$ be the endpoint margin from initial state $W_0+V_0s$. Bounded updates imply $g_j(s,h)=s+O(h)$ uniformly in $(W_0,s)$. The derivative of each update differs from the identity by at most $hL_K$ in operator norm. The derivative of their composition therefore differs from the identity by at most $(1+hL_K)^{n_0+n}-1$. It follows that
\[
 |\del_s g_j(s,h)-1|\le \sqrt2\,\norm{V_0}_F\{(1+hL_K)^{n_0+n}-1\}.
\]
For sufficiently small $h$ both functions are strictly increasing onto $\R$, each with a unique root $r_j=O(h)$. At $s=r_\LL$, \eqref{eq:second-margin} gives the value of $g_\HH$ since $g_\LL$ vanishes there. The function $\mathcal B$ is bounded and globally Lipschitz. Applying the mean value theorem to $g_\HH$ between its root and $r_\LL$ gives
\[
 |r_\HH-r_\LL|
 =\binom n2 h^2|\mathcal B(W_0)|+O(h^3).
\]
This estimate also holds where $\mathcal B(W_0)=0$, by the reverse triangle inequality. The conditional reversal event is the interval strictly between the roots. There $f_0(s)=f_0(0)+O(h)$ uniformly. Integrating and then averaging over $W_0$ proves \eqref{eq:quad}, with conditioning understood via the Gaussian regression law.

\paragraph{Strict positivity.}
By \cref{lem:mixed}, the Gaussian law of $W_0$ has full support on $\{\ms=0\}$. In this hyperplane set all logits to zero except $Z_{x a}=Z_{x,14}=1$ for $x=(3,p)$. Only this row has a nonzero candidate probability contrast. Its inner product with $D_x$ is $(P_{x,17}-P_{x,14})/2\ne0$, and $K_{\star x}\kappa>0$. Hence $\mathcal B$ is nonzero on a relatively open set of positive conditional probability. The density $f_0(0)$ is positive and the coefficient is finite by boundedness.
\end{proof}

%% file: sections/finite.tex
\section{Angular velocity at finite width}
\label[appendix]{app:finiteproofs}

We work in the main setting of \cref{sec:finite}. The proof first fixes $d$ and differentiates the training trajectory at $h=0$. Only after integrating the reversal event at that width do we estimate the resulting coefficient as $d$ varies.

\subsection{An inverse moment for the target feature}
\label[appendix]{app:negative}

\begin{lemma}[Small feature norms]\label[lemma]{lem:inverse}
For $d\ge5$, $R>0$ almost surely and
\[
 \E R^{-2}\le \frac1d+\frac{\eps}{s(d-3)} .
\]
\end{lemma}

\begin{proof}
If $g\sim\calN(0,I_m)$, $\mu\ne0$, $m\ge4$ and $\lambda>0$, Tonelli's theorem and Gaussian integration give
\begin{align*}
 \E\norm{\mu+\lambda g}^{-2}
 &=\int_0^\infty(1+2\lambda^2t)^{-m/2}
       \exp\!\left(-\frac{t\norm\mu^2}{1+2\lambda^2t}\right)\,dt\\
 &=\int_0^{1/(2\lambda^2)}(1-2\lambda^2u)^{m/2-2}e^{-u\norm\mu^2}\,du
 \le \norm\mu^{-2}.
\end{align*}
The substitution is $u=t/(1+2\lambda^2t)$. The inequality is an equality at $\lambda=0$.

Identify the range of $P_d$ with $\R^{d-1}$. Conditional on $Q_p,E_0,V$, the projected vector $P_d X_\star$ is $P_d Q_p$ plus an isotropic Gaussian from $O$, with possibly zero conditional variance. Conditional on $X_\star,W$, $P_d H_\star$ is $P_d X_\star$ plus another such Gaussian from $N$. The centers in these two applications are nonzero almost surely, starting with the nondegenerate projected embedding. Since $\norm{P_d Q_p}^2/s$ has a chi-square law with $d-1$ degrees of freedom, successive application of the inequality gives
\[
 \E\norm{P_d H_\star}^{-2}\le\E\norm{P_d X_\star}^{-2}
 \le\E\norm{P_d Q_p}^{-2}=\frac1{s(d-3)} .
\]
Finally $R^{-2}=d^{-1}+\eps\norm{P_d H_\star}^{-2}$ by the definition of LayerNorm. The dimension restriction is sufficient for this proof.
\end{proof}

\subsection{Conditioning on the initial tie}
\label[appendix]{app:angular}

\begin{proof}[Proof of Theorem~\ref{thm:first}, coefficient formula]
Write $S(\theta)=\ms(Z(\theta))$. With $T(\theta)=\inner{D}{Z(\theta)}_F$, the first-step parameter difference is $h\Lambda\nabla T$. For the full trajectory write $\theta_{t+1}(h)=\theta_t(h)-h\Lambda\nabla\ell_{Y_t}(\theta_t(h))$. Differentiation at $h=0$ gives
\[
 \theta_{t+1}'(0)=\theta_t'(0)-\Lambda\nabla\ell_{Y_t}(\theta_0).
\]
Thus the derivative of the endpoint parameter difference equals $n\Lambda\nabla T(\theta_0)$. The readout part of $\nabla S$ is supported on $a,b$, where the readout part of $\nabla T$ vanishes. Its hidden part is $(\del_\vartheta\phi_\star)\T w$, while the hidden part of $\nabla T$ is $\sum_x(\del_\vartheta\phi_x)\T U D_x\T$. This proves \eqref{eq:derivative}.

Let $\sigma^2=2\tau^2/d$. The readout difference $w$ is $\calN(0,\sigma^2 I_d)$ and is independent of the hidden parameters, the other readout columns and the candidate mean $(U_a+U_b)/2$. Denote these latter quantities together by $\mathcal H$. They determine $R,e,\Pi,v$. Given $\mathcal H$, the scalar $q=e\T w$ and vector $w_\perp=\Pi w$ are independent Gaussians with variances $\sigma^2$ and $\sigma^2\Pi$, respectively. In particular, conditional on $\eta=(\mathcal H,w_\perp)$ the density of $q$ is still $f_\sigma$, the centered Gaussian density with variance $\sigma^2$. No independence at a positive training time is used.

For fixed $\eta$, reconstruct the readouts from their mean and $w=qe+w_\perp$, and write the resulting endpoint margins as $S_j(q,h)$. We have $S_j(q,0)=Rq$. For every fixed $t$, continuous differentiability of the finite iteration gives
\begin{equation}
 \frac{S_j(ht,h)}h\longrightarrow Rt+\alpha_j,\qquad
 \alpha_j=\del_h S_j(0,0),\qquad
 \alpha_\HH-\alpha_\LL=n w_\perp\T v .
 \label{eq:linear-tie}
\end{equation}
In particular $\alpha_j$ can contain contributions from the common phase and the evolving candidate readout. Their cancellation in the difference is sufficient.

\paragraph{A dominating function.}
At fixed $d,n_0,n$ there exist deterministic constants $C,L$ such that, for $0<h\le1$,
\begin{equation}
 |S_j(q,h)-Rq|\le h C(1+\norm\eta+|q|)^L .
 \label{eq:poly}
\end{equation}
To see this, the reconstructed initial parameter norm is bounded by a constant times $1+\norm\eta+|q|$ since $\norm e=1$. The feature map and its first derivatives grow at most polynomially in parameter norm by \eqref{eq:model}, the bounded derivatives of SiLU and the lower bound $\sqrt\eps$ on normalization denominators. The softmax residual is bounded, so the same is true of each loss gradient. By induction the states along any fixed number of updates have polynomial bounds in the initial norm, uniformly over $h\in[0,1]$. Summing the increments gives $h$ times such a polynomial for the total displacement. Integrating the margin gradient along this displacement proves \eqref{eq:poly}.

Write $\mathcal E_h=\{S_\HH S_\LL<0\}$. Opposite signs require $R|q|\le h C(1+\norm\eta+|q|)^L$. On $|q|>1$ we therefore have
\[
 \frac{\Ind_{\mathcal E_h}\Ind_{\{|q|>1\}}}{h}
 \le \frac{C(1+\norm\eta+|q|)^L}{R}.
\]
The right side is integrable by Cauchy--Schwarz and \cref{lem:inverse}, since $\norm{w_\perp},|q|\le\norm w$ and all fixed-dimensional Gaussian moments are finite. The left side tends pointwise to zero almost surely. This region contributes $o(h)$.

On $|q|\le1$, substitute $q=ht$ in the conditional integral. After dividing the probability by $h$, the integrand with respect to $dt$ and the law of $\eta$ is
\[
 \Ind_{\{|ht|\le1\}}\Ind_{\{S_\HH(ht,h)S_\LL(ht,h)<0\}} f_\sigma(ht)
 \ \le\ f_\sigma(0)\Ind_{\{|t|\le C(2+\norm\eta)^L/R\}} .
\]
The dominating interval has finite expected length by the same moment bound. For each $\eta$ with $R>0$, the exceptional roots in \eqref{eq:linear-tie} form a Lebesgue-null set of at most two points. Away from these roots, the sign indicator converges to the indicator of the open interval between the limiting roots. If they coincide this interval is empty. Dominated convergence gives
\[
 \lim_{h\downarrow0}\frac{p_d(h)}{nh}
 = f_\sigma(0)\E\frac{|w_\perp\T v|}{R}
 =\frac{1}{\sqrt{2\pi}\sigma}\E\frac{\sigma\sqrt{2/\pi}\norm{\Pi v}}{R}
 =\frac1\pi\E\frac{\norm{\Pi v}}R .
\]
The second equality conditions on $\mathcal H$. Finiteness follows from \cref{lem:inverse} and the polynomial derivative bounds. This calculation requires no global monotonicity in $q$.
\end{proof}

\subsection{Strict positivity at every fixed width}
\label[appendix]{app:witness}

\begin{proof}[Positivity in Theorem~\ref{thm:first}]
Choose orthonormal vectors $u,z$ in the centered subspace. At a deterministic parameter point take
\[
 E_i=0\ (\forall i),\quad Q_p=u,\quad Q_r=2u,\quad V=O=I_d,\quad W=N=0,\quad
 U_{14}=z,\quad U_{17}=-z .
\]
Set the other readouts and predicate embeddings to zero. At each predicate the features and their derivatives with respect to the shared hidden parameters are identical across entities. The corresponding terms of $\nabla T$ cancel because $\sum_i D_{iqk}=0$. Among the entity-specific blocks only $E_0$ affects the target feature. The only terms of $\nabla_{E_0}T$ come from predicates $p,r$, with readout directions $z,-z$ by \eqref{eq:tensor}.

For $q\in\{p,r\}$, $H_{0q}=Q_q+\LN(Q_q)/2$ is parallel to $u$. Applying \eqref{eq:ln} at $E_0=0$ and at $H_{0q}$ shows that the derivative from $E_0$ to $\phi_{0q}$ and its transpose both take $z$ to $c_q z$, with
\[
 c_q=\left(2\sqrt\eps\,\sqrt{\eps+\norm{Q_q+\LN(Q_q)/2}^2/d}\right)^{-1}.
\]
The scalar $t+t/(2\sqrt{\eps+t^2/d})$ is strictly increasing for $t>0$, hence $c_p\ne c_r$. Since $R>0$ and $e=u$ at this point, $\Pi v=0.01 c_p(c_p-c_r)z\ne0$. Continuity gives a neighborhood with positive integrand. Every such neighborhood has positive initialization probability at fixed $d$. This proves $a_d>0$. The construction uses the positive embedding learning rate in the main setting.
\end{proof}

\subsection{A matching upper and lower bound in width}
\label[appendix]{app:width}

We prove the more precise estimate
\begin{equation}\label{eq:lower}
 \liminf_{d\to\infty}\sqrt d\,a_d
 \ \ge\ \frac{\tau}{\pi}\sqrt{\frac{2}{\pi}}\,
 c_{\Red}\norm{\Dstar}_2>0 .
\end{equation}
\begin{proof}[Proof of the width bounds in Theorem~\ref{thm:first}]
Condition on the hidden parameters. Then $v=\sum_k B_k U_k$ is centered Gaussian with fixed $B_k=\sum_x D_{xk}A_\star A_x\T$. By \cref{lem:deriv}, $M_d=\max_x\norm{A_x}_{\op}$ has uniformly bounded moments and $\norm{B_k}_F\le\sqrt d\,\norm{B_k}_{\op}\le\sqrt d\,M_d^2\sum_x |D_{xk}|$. Thus
\[
 \E\norm v^2=\frac{\tau^2}{d}\sum_k\E\norm{B_k}_F^2=O(1),\qquad
 a_d\le\pi^{-1}\sqrt{\E\norm v^2\,\E R^{-2}}=O(d^{-1/2}).
\]

\paragraph{From a hidden kernel entry to a trace.}
For a fixed answer $\ell$ and query $x$, put $C_x=A_\star A_x\T$. The hidden contribution to the empirical kernel between $(\xstar,\ell)$ and $(x,\ell)$ is $U_\ell\T C_x U_\ell$. Conditional on $\vartheta$,
\begin{align*}
 \E[U_\ell\T C_x U_\ell\mid\vartheta]&=\frac{\tau^2}{d}\tr C_x,\\
 \Var(U_\ell\T C_x U_\ell\mid\vartheta)
 &=\frac{2\tau^4}{d^2}\left\|\frac{C_x+C_x\T}{2}\right\|_F^2
 \le\frac{2\tau^4}{d}M_d^4 .
\end{align*}
Diagonalizing the symmetric part gives both identities. The expected variance is $O(d^{-1})$. Thus the conditional mean has the same probability limit $\tau^2(\Red)_{\star x}$ as the quadratic form (\cref{lem:joint}, $\rho=1$). Summing over $x$ with weights $D_{xk}$ gives
\begin{equation}
 d^{-1}\tr B_k\pp\sum_x(\Red)_{\star x}D_{xk}=c_{\Red}D_{\star k}.
 \label{eq:trace}
\end{equation}
The last equality uses \eqref{eq:kd} for $\Red$. Also $|\tr(\Pi B_k)-\tr B_k|=|e\T B_k e|\le\norm{B_k}_{\op}=O_p(1)$. Thus \eqref{eq:trace} holds with $\Pi B_k$ in place of $B_k$ simultaneously for all 28 columns.

\paragraph{From a trace to the expected angular speed.}
For any centered Gaussian vector $X$,
$\E\norm X\ge\sqrt{2/\pi}\,(\E\norm X^2)^{1/2}$. Indeed, if the covariance trace is positive, normalize its eigenvalues to weights $\omega_i$ summing to one. For standard normal coordinates $g_i$ the concavity inequality $\sqrt{\sum_i\omega_i g_i^2}\ge\sum_i\omega_i|g_i|$ gives the claim. The zero-trace case is immediate.

Apply this bound conditional on $\vartheta$ to $\Pi v$, whose conditional second moment is $(\tau^2/d)\sum_k\norm{\Pi B_k}_F^2$. Since $R\le\sqrt d$ and $|\tr(\Pi B_k)|\le\sqrt d\,\norm{\Pi B_k}_F$,
\[
 \sqrt d\,a_d
 \ge \frac1\pi\E\norm{\Pi v}
 \ge \frac{\tau}{\pi}\sqrt{\frac{2}{\pi}}\,
 \E\left[\left(\sum_k\left|\frac{\tr(\Pi B_k)}{d}\right|^2\right)^{1/2}\right].
\]
The bracketed norm converges in probability to $c_{\Red}\norm{\Dstar}_2$. For any smaller positive constant, the probability of exceeding it tends to one, proving \eqref{eq:lower}. Positivity follows from \cref{lem:mixed} and $\norm{\Dstar}_2=1/\sqrt2$.
\end{proof}

%% file: sections/checks.tex
\clearpage
\section{Checking predictions against training runs}\label[appendix]{app:response}
\shorthead{Numerical checks}
\subsection{Computing the angular coefficients}
\label[appendix]{app:figure}

\Cref{fig:geometry}B plots $2\widehat a_{128}h$ and $\widehat A_\star h^2$. For panel C we differentiate $\phi_\star$ along $\Lambda_{\hid}\nabla_\vartheta T$, average $\norm{\Pi v}/(\pi R)$ at each width and bootstrap the scaled mean (5,000 draws, 2.5th and 97.5th percentiles).
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Width $d$ & 16 & 32 & 64 & 128 & 256 & 512 & 1024\\
\midrule
Draws & 2,048&1,536&1,024&768&384&160&64\\
$\widehat a_d$ & .17270 & .07880 & .04208 & .02343 & .01419 & .00877 & .00587\\
$\sqrt d\,\widehat a_d$ & .691 & .446 & .337 & .265 & .227 & .199 & .188\\
\bottomrule
\end{tabular}
\end{center}

We evaluate \eqref{eq:moments} by 96-point Gauss--Hermite quadrature in each of two independent normal coordinates (sum and difference), giving $c_\Gamma\simeq0.020688$, $c_{\Red}\simeq0.400679$ and $\kappa\simeq0.113004$. The right side of \eqref{eq:lower} is approximately $0.03454$. We draw 16,384 independent copies of $Z_0$ and project each to $W_0$ by the Gaussian regression in \cref{app:quadratic}. The sample mean of $f_0(0)|\mathcal B(W_0)|$ gives $\widehat A_\star=9.153\times10^{-5}$ with Monte Carlo standard error $7.51\times10^{-7}$.

\subsection{Paired runs}\label[appendix]{app:protocol}
The experiments use double precision. For width $d$ and zero-based index $i$, we seed NumPy's PCG64DXSM generator with the sequence $(20261219,15,j,d,i)$ and draw standard normals for $E,Q,V,O,W,N,U$ in row-major order. We then apply the scales in Appendix~\ref{app:data}. The main experiment uses $j=0$. The pilot and new samples in Table~\ref{tab:center} use $20261220$ and $20261221$ in place of $j$, respectively. Both use $n_0=150$ and $d=128$.

For Table~\ref{tab:main} we compute $F$ from the gradients of all 896 logits at the split. Keeping just the 28 diagonal blocks of size $32\times32$ gives $B$. We change only the predictor. Each uses the same checkpoint logits and is compared with the same network runs.

The 63 reversals in 768 runs give a pointwise exact binomial 95\% interval of $6.4$--$10.4\%$ over initializations for this table. Both absolute margins exceeded $0.01$ in 58 of them. The diagnostic grew from 128 to 768 pairs after inspection. The 640 additional predictions used existing runs. In a post hoc comparison with 80 slots, the number of reports by $F$, choosing the smallest predicted absolute centers found 47 reversals. Including the predicted gaps gained 13 hits and lost five.

On the 160 runs in Figure~\ref{fig:width}C, the gap skill of $F$ fell from $86.75\%$ at 150 steps to $-238.25\%$ at 6,000. Reordering floating-point operations changed one reversal flag in 160 at 6,000 steps. At 150 steps the same check changed none of the 768 width-128 flags.

\paragraph{Replaying the opening example.}
The accompanying source includes a short NumPy implementation of the block. It generates initialization 18, trains both copies and checks the final logits against the recorded scores. A separate script recomputes Tables~\ref{tab:main}--\ref{tab:city} from saved outputs.

\clearpage
\begin{placedfigure}
\includegraphics[width=\linewidth]{figures/width.pdf}
\caption{A and B. Here $K_0$ starts at the network's initial logits and simulates both phases. The network's RMS gap falls with width, while its step-150 reversal frequency varies nonmonotonically. C. Both kernels start at the trained split on the same 160 runs at width 128. Bars and shading give pointwise 95\% intervals, exact binomial in B and bootstrap over initializations (5,000 draws) in A and C.}
\label{fig:width}
\end{placedfigure}

\subsection{Differentiating a full training run}\label[appendix]{app:jets}
For the SiLU network set $s(\theta)=\ms(Z(\theta))$, $T(\theta)=\inner{D}{Z(\theta)}_F$ and $Y(t)=\bar Y+tD/2$. A branch update takes the form
\[
 \theta_{k+1}(t)=f(\theta_k(t))+t b(\theta_k(t)),\quad
 f(\theta)=\theta-h\Lambda\nabla\ell_{\bar Y}(\theta),\quad
 b(\theta)=\tfrac h2\Lambda\nabla T(\theta).
\]
Let $r_k=\theta_k'(0)$ and $z_k=\theta_k''(0)/2$. The checkpoint stays fixed, so $r_0=z_0=0$. With subscripts indicating evaluation at $\theta_k(0)$ and $A_k=f'_k$, differentiating gives
\begin{equation}\label{eq:jet}
 \begin{aligned}
 r_{k+1}&=A_k r_k+b_k,\\
 z_{k+1}&=A_k z_k+\tfrac12 f_k''[r_k,r_k]+b'_k r_k,\\
 g_n&=2S_n'(0)=2s'_n r_n,\qquad
 q_n=\tfrac12 S_n''(0)=s'_n z_n+\tfrac12 s_n''[r_n,r_n].
 \end{aligned}
\end{equation}
At each step $b_k$ contributes a new response. Every subsequent $A_k$ transforms the earlier responses. This explains why extrapolating the first update alone can fail. The matrices $A_k$ in this recursion are update Jacobians, distinct from the feature Jacobians in \eqref{eq:velocity}.

For each fixed initialization, width and number of updates, the derivatives $S_n^{(j)}(t)$ for $1\le j\le4$ are $O(h^j)$ uniformly on $|t|\le1$ as $h\downarrow0$ in both phases. To see this, the iterates stay in a compact neighborhood of initialization, since the increments have a factor $h$ and the number of steps is fixed. Differentiate the increment $h(a(\theta)+t\,c(\theta))$ a total of $j$ times. The orders of the parameter derivatives sum to $j$ or to $j-1$ if one derivative hits $t$. Induction from the fixed checkpoint gives the claim, which composition with $s$ preserves. This pathwise argument gives no bound uniform in $n$.

\paragraph{Checks at the training step size.}
On the 256 new pairs, the uncorrected midpoint gave six false alarms and three misses. After correction both predicted winners agreed with the network on all 16 reversals. In the pilot the four false alarms and four misses fell to one of each.

At step 600 on the 64 longer pilot runs, predicting the gap by $t g_n$ gave $99.94\%$ skill at $t=0.25$, $99.01\%$ at $t=0.5$ and $86.90\%$ at $t=1$. At step 1,200 the full-change skill fell to $59.83\%$. Reordering arithmetic moved at least one endpoint by over $10^{-6}$ on 58 of 64 pairs without changing reversal flags. Both numerical sensitivity and Taylor approximation error can matter at this horizon.

%% file: sections/other.tex
\clearpage
\section{Two experiments with learned attention}\label[appendix]{app:larger}
\shorthead{Experiments with learned attention}
We used full-batch cross-entropy averaged over example multiplicities. At the split we copied the weights, optimizer moments and step counter. Both experiments used single precision during training, no dropout or weight decay, and Adam parameters $(0.9,0.999)$ with numerical offset $10^{-8}$.

\subsection{Four-layer decoder}
We took four blocks of eight entities from Appendix~\ref{app:data}. They shared predicates and answers $0,1,22,23$. Each had 24 private answers, giving 100 in all. For local entity 0 we compared private answers of entities 1 and 2 at $p$ and $r$, giving eight queries per initialization. Across the four blocks we used all four sign pairs $(s,t)\in\{-1,1\}^2$ in $(\lambda_0,\ldots,\lambda_3)=(3s/4,5t/8,-5t/8,-3s/4)$.

Each block of the network had four learned causal heads, width 128, and a 256-unit SiLU feedforward layer. There were no biases or positional embeddings. LayerNorm preceded each sublayer and the final readout, with fixed gain one, zero offset and $\eps=10^{-5}$. The standard deviation of independent Gaussian entries was $0.12$ for embeddings and the untied readout, and $0.65$ divided by the square root of the input width for internal matrices. We used Adam \citep{kingma2015} at $10^{-3}$ for 150 common and 150 separate steps. We recomputed margins in double precision for seeds 761000 through 761127.

We expected an exclusive assignment to favor the candidate associated with the more similar entity under predicate $f$. Only 146 of the 322 reversals followed that direction. Replacing the attribute contrast $(1,1,-1,-1)$ of entities 1 and 2 by $(1,-1,1,-1)$ gave 323 reversals in 1,024 comparisons. These results leave the direction of a reversal unexplained.

\subsection{GPT-2 fine-tuning}
We used one eight-entity block, mapping the predicates to spring travel, college subject, sport and summer travel. After multiplying the tables by 16, we added a distinct winter destination with multiplicity 48 for each of the four reference people (local indices $1,2,5,6$). The other four had no winter records. Each branch had 36 distinct prompts and total multiplicity 1,472. For every mapping the three pairwise count tables, all candidate records and all token-position pair counts agreed between the two fine-tuning sets. Pretraining was unrestricted.

Each record contained six tokens. The model predicted the sixth from the first five. We used the same 124M-parameter GPT-2 checkpoint in eight mappings (seeds 831200 through 831207). We trained all layers including tied input and output weights with AdamW \citep{loshchilov2019} at $5\times10^{-5}$ for 40 common and 20 separate updates. Greedy choice was over the full vocabulary. For each mapping we evaluated four held-out winter prompts and eight spring or summer prompts seen with other answers.

The other winter swap occurred in a different mapping. For \emph{In winter, William visits}, copy $\HH$ chose Madrid and copy $\LL$ chose Hamburg. The prompts share templates and a checkpoint, so the 32 winter cases cannot be treated as independent training runs.